\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[letterpaper,textwidth=6.38in,textheight=9.02in,centering,footskip=28pt]{geometry}
\usepackage{array,amsmath,amssymb,amsthm,mathtools,booktabs,graphicx,xcolor,caption}
\definecolor{accent}{HTML}{163D63}
\usepackage[colorlinks,linkcolor=accent,citecolor=accent,urlcolor=accent,pdftitle={Global attraction and uniform relaxation in complex-balanced reaction-diffusion systems}]{hyperref}
\hypersetup{pdfauthor={},pdfcreator={},pdfproducer={}}
\author{}
\newcommand{\PalomarID}{}
\newcommand{\leanname}[1]{\texttt{\detokenize{#1}}}
\newcommand{\keywords}[1]{\par\smallskip\noindent\textit{Keywords.} #1}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\numberwithin{equation}{section}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\R}{\mathbb R}
\newcommand{\D}{\mathcal D}
\newcommand{\B}{\mathcal B}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathcal R}
\newcommand{\I}{\mathcal I}
\newcommand{\M}{\mathcal M}
\newcommand{\eps}{\varepsilon}
\newcommand{\1}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\BB}{\textup{BB}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\dist}{dist}

\DeclareMathOperator{\spec}{spec}
\DeclareMathOperator{\arsinh}{arsinh}
\DeclareMathOperator{\diag}{diag}
\allowdisplaybreaks[2]
\begin{document}
\begin{center}
{\LARGE\bfseries Global attraction and uniform relaxation in\\[3pt] complex-balanced reaction--diffusion systems\par}
\vspace{1em}
17 December 2026
\end{center}
\begin{abstract}
AIM problem 484 asks whether bounded positive classical solutions of complex-balanced reaction--diffusion systems converge to equilibrium even when their class contains boundary equilibria. We prove that every global renormalized solution with finite initial entropy converges to the positive equilibrium if the initial data put positive mass in every siphon. Each solution admits a unique continuous $L^1$ representative, for which convergence holds in ordinary time. Among all profiles with prescribed means in one class and a common entropy bound, attraction is uniform exactly when the initial mass in every siphon has a common positive lower bound. No positive conservation law is required. We use an entropy cutoff to control large concentrations and localize Mislan's multipoint boundary barrier to a bounded set of spatial means. The argument allows initially segregated species. For constant diagonal diffusion we identify the leading Neumann modes and the sharp polynomial factor in the exponential decay bound. A catalytic cycle separates the delay caused by a scarce seed from the effect of a defective eigenvalue. Lean proofs cover the attraction, rate and interval estimates, including a 109-minute guarantee for bounded parabolic solutions. The finite-volume comparisons are numerical.
\end{abstract}

\section{The role of the initial support}
If a species disappears, can the reactions that produce it still run? In the cycle in Figure~\ref{cycle}, all reactions require the catalyst $C$. If $C$ is absent everywhere, the reactions stop. If it is present initially in even a small part of the domain, diffusion and reaction together can restore all three species. We ask which initial amounts guarantee recovery, and when they also give a common bound on the time it takes.

\begin{figure}[!ht]
\centering\includegraphics[width=.94\linewidth]{figures/cycle.pdf}
\caption{The catalyst $C$ appears in every source complex. Right, the spatially homogeneous solution of Section~\ref{example} from $(1.5,1,10^{-6})$ mM with $(k,\gamma)=(0.002,0.005)\,\mathrm{s}^{-1}$. The vertical line marks half activation of $C$. The inset shows the linear growth of $e^{kt}(b-1)$ at late times, with time in minutes.}\label{cycle}
\end{figure}

Consider finitely many reactions, written as arrows $e: \alpha_e\to\beta_e$ between complexes in $\mathbb N_0^N$, with rates $k_e>0$. Zero complexes, multiple linkage classes and an empty reaction set are allowed. Take $N\ge1$ and put
\[
 S=\operatorname{span}\{\beta_e-\alpha_e\},\qquad
 R(u)=\sum_e k_e u^{\alpha_e}(\beta_e-\alpha_e),\qquad 0^0=1.
\]
Suppose that at some $r\in(0,\infty)^N$ the total incoming flux equals the total outgoing flux at each complex, with edge flux $k_e r^{\alpha_e}$. This is complex balance. On a bounded connected Lipschitz domain $\Omega\subset\R^n$, $n\ge1$, use volume normalized to one, spatial average $\av{\cdot}$, and initially consider
\begin{equation}\label{pde}
 u_t=D\Delta u+R(u),\qquad \partial_\nu u=0,\qquad D=\diag(d_i),\quad d_i>0 .
\end{equation}
Write $m=\av{u}$ for the spatial mean and $m_0=\av{u_0}$ for its initial value. The \emph{compatibility class} of $m_0$ is $(m_0+S)\cap[0,\infty)^N$. Equivalently, it consists of the nonnegative vectors that agree with $m_0$ on every linear invariant $v\in S^\perp$. Define the relative entropy density by
$h_r(v)=\sum_i(v_i\log(v_i/r_i)-v_i+r_i)$ with continuous values at zero. Data are nonnegative with $\av{h_r(u_0)}<\infty$.

A \emph{siphon} is a nonempty set of species $Z$ such that every arrow with a target containing a member of $Z$ has a source containing a member of $Z$ \cite{ss}. Put $s_Z(v)=\sum_{i\in Z}v_i$. Call the initial data, or their mean $m_0$, \emph{seeded} if $s_Z(m_0)>0$ for every siphon $Z$. In the example, $\{C\}$ is a siphon. The criterion concerns total amounts, so different species need not occupy the same region initially.

\begin{theorem}[Attraction and support]\label{main}
If $m_0$ is seeded ($s_Z(m_0)>0$ for each siphon $Z$), the class $m_0+S$ has a unique positive equilibrium $q$, which is complex balanced. Every global renormalized solution in the sense of \eqref{weak} has a unique continuous $L^1$ representative starting at $u_0$, and for this representative
\[
 \lim_{t\to\infty}\sum_i\norm{u_i(t)-q_i}_1=0,\qquad
 \lim_{t\to\infty}\av{h_q(u(t))}=0.
\]
The original measurable solution therefore has integrable spatial slices almost everywhere and converges in $L^1$ in the essential-time sense.

If the seed condition fails, \eqref{pde} admits a solution confined to a proper face. For each global solution the set of species present on almost every slice eventually stabilizes. The solution converges to the equilibrium selected by the active compatibility class at a restart after stabilization.
\end{theorem}

\paragraph{Scope.}
For unseeded data, \leanname{prescribed_existence} constructs a solution on a proper face. The proofs \leanname{seeded_attraction} and \leanname{active_attraction} apply to every solution. Uniqueness here concerns the representative of a given solution and the selected equilibrium.

\begin{theorem}[Uniform attraction]\label{uniform}
Fix the chemistry, domain, $D$, a positive balanced $q$, and $M<\infty$. Let $\M$ be any nonempty set of nonnegative means in $q+S$ with $h_q(m)\le M$. Include all solutions with $m_0\in\M$ and $E(0)=\av{h_q(u_0)}\le M$. Then
\begin{equation}\label{seed}
 \inf_{m\in\M}\min_{Z\ \mathrm{siphon}}s_Z(m)>0,\qquad \min\varnothing=+\infty ,
\end{equation}
is equivalent both to uniform convergence of $E(t)$ to zero and to uniform $L^1$ attraction. Uniformity takes the supremum over solutions and all $t\ge T$ as $T\to\infty$. For a prescribed lower bound $\gamma_0>0$ in \eqref{seed}, the time to reach a given tolerance depends only on $\gamma_0,M,q$, the domain, the chemistry and the ellipticity bounds of $D$ (lower and upper bounds on the $d_i$).
\end{theorem}

\paragraph{Scope.}
The Lean theorem \leanname{prescribed_criterion} proves both equivalences at fixed coefficients. The sufficiency proof in \leanname{uniform_attraction} gives a common time even when the coefficients vary.

Theorems~\ref{main} and \ref{uniform} extend to species-dependent uniformly elliptic spatial tensors and common incompressible transport as specified below. For \eqref{pde}, Theorem~\ref{rate} gives the sharp scale $(1+t)^{p-1}e^{-\rho t}$ in $L^1$. The exponent $\rho$ and Jordan index $p$ are computed from finitely many Neumann modes. Fast local entropy dissipation alone need not identify either parameter.

\paragraph{Context.}
The entropy method for complex balance gives quantitative convergence in the absence of boundary equilibria \cite{dft,ft}. In their presence Fellner and Tang \cite[Thm.~1.2]{ft} use a time-dependent lower bound along the solution with divergent integral. Mislan's multipoint boundary barrier \cite{bb} (hereafter \BB) replaces that hypothesis for conservative systems. We use its local computations throughout Section~\ref{local}, including the entire selector construction. The distinction between a bound on an entire class and a bound on the means actually visited is crucial. For example, the class of equal means for $A+B\rightleftharpoons 2A+2B$ is an unbounded ray, yet a fixed entropy budget bounds both means along the solution.

\paragraph{Proof strategy.}
Small dissipation identifies possible limits, but it does not distinguish a positive equilibrium from a boundary equilibrium. Section~\ref{sol} uses a cutoff in entropy to bound the means and to show how the set of present species grows. Section~\ref{local} then constructs a quantity whose decrease near a boundary face costs dissipation. Section~\ref{family} proves the uniform result first. The key is to find a time when the solution still has enough of each species, yet too little dissipation remains to reach the face. The individual result follows by taking a family with one initial mean.

Once entry into a neighborhood of equilibrium is established, Section~\ref{spectral} determines the decay rate there. Section~\ref{example} separates this final relaxation from the initial delay caused by a scarce catalyst. The ODE attraction result follows by specialization and is never used as an input.

\begin{table}[!ht]
\centering\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.18\linewidth}>{\raggedright\arraybackslash}p{.29\linewidth}>{\raggedright\arraybackslash}p{.25\linewidth}>{\raggedright\arraybackslash}p{.20\linewidth}@{}}
\toprule
Boundary case & Solutions and data & Additional control & Conclusion\\\midrule
\cite[Thm.~1.2]{ft} & Renormalized, finite entropy in the specified class & Integral condition along the path & Entropy decay\\
\BB\ Thm.~1.1 & Renormalized, smooth strictly positive data & Positive linear invariant & Essential $L^1$ limit\\
AIM 484 \cite{aim} & Classical, smooth compatible positive data & Global upper bound & Asks for $L^1$ limit\\
Theorem~\ref{main} & Renormalized, finite entropy, seeded siphons & No positive law or path bound & Ordinary $L^1$ limit\\
\bottomrule
\end{tabular}
\caption{Each row allows compatible boundary equilibria. The ordinary limit in the last row concerns the continuous representative.}
\end{table}

\section{Solutions, entropy and the initial trace}\label{sol}
Allow the more general equation
\[
 \partial_tu_i+b\cdot\nabla u_i=\operatorname{div}(A_i\nabla u_i)+R_i(u),
 \qquad \nu\cdot A_i\nabla u_i=0.
\]
Here $A_i(t,x)$ are measurable symmetric spatial matrices with $d_- I\le A_i\le d_+ I$, $0<d_-\le d_+<\infty$, and $b$ is a common bounded smooth divergence-free velocity tangent to the boundary. Take $A_i=d_i I,\ b=0$ for \eqref{pde}. For these general coefficients the attraction estimates apply to every global solution satisfying \eqref{weak} below. The formal existence proof uses the integral form of the transport condition, $\av{b(t,\cdot)\cdot\nabla\psi}=0$ for every ambient $C^1$ function $\psi$. For \eqref{pde}, Fischer's theorem also gives existence. Uniform attraction allows the coefficients to vary within the same ellipticity bounds.

\paragraph{Solution convention.}
Require jointly measurable $u_i\ge0$, with $\sqrt{u_i}\in H^1(\Omega)$ on almost every slice and measurable $p_i=\nabla\sqrt{u_i}$ square integrable on every finite cylinder. Set $g_i=2\sqrt{u_i}\,p_i$. For each smooth ambient concentration test $f$ with compactly supported derivative and smooth compact ambient space-time test $\eta$ vanishing from $T$ onward require
\begin{equation}\label{weak}
\begin{aligned}
0={}&\av{\eta(0)f(u_0)}+\int_0^T\bigg\langle
 (\eta_t+b\cdot\nabla\eta)f(u)+\eta Df(u)R(u)\\
 &\qquad-\sum_i f_i(u)\nabla\eta\cdot A_i g_i
 -\eta\sum_{ij} f_{ij}(u)g_i\cdot A_jg_j\bigg\rangle\dd t .
\end{aligned}
\end{equation}
The spatial test $\eta$ need not vanish on $\partial\Omega$. This is how \eqref{weak} encodes the no-flux condition. We call a smooth $f$ on $\R^N$ with compactly supported derivative an \emph{admissible test}. For tests defined near the nonnegative cone $[0,\infty)^N$ and constant there outside a compact set, we subtract the constant, multiply by a smooth bump supported in the neighborhood and then restore the constant. In particular $u_0$ denotes the prescribed trace, irrespective of the value of a measurable representative at zero.

On a bounded Lipschitz domain the $H^1$ extension theorem and mollification give strong approximation by restrictions of ambient smooth functions, recovering the convention of \BB, Appendix A, on $C^1$ domains. We use connected-domain Poincaré with constant $C_P$, compact $H^1\hookrightarrow L^2$, and $H^1\hookrightarrow L^{2+\eta_*}$ for some $0<\eta_*\le1$ (take $\eta_*\le4/(n-2)$ if $n>2$). These follow from extension, Rellich compactness and the Euclidean Sobolev inequality, with Poincaré by contradiction since zero gradient implies constancy. Bounded $H^1$ tests can be approximated with a common bound by truncating the extension before smoothing. For smooth compactly supported $f$, the map $y\mapsto f((y_i^2)_i)$ has bounded derivative, so the Sobolev chain rule gives $\nabla f(u)=\sum f_i g_i$.

\paragraph{Existence used here.}
For \eqref{pde} Fischer's existence theorem \cite[Thm.~1]{fischer}, restated in \cite[Def.~2 and Thm.~3]{weakstrong}, supplies solutions. Indeed the domain is Lipschitz, the diffusion is bounded elliptic, the drift and inflow are zero, and one can take the entire boundary as the zero diffusive flux part. The polynomial rates are locally Lipschitz and quasi-positive because every consumption contains its own reactant. The entropy condition follows from \eqref{balance} below with reference $r$. Finite initial entropy gives $L^1$ and integrable $u_{0i}\log u_{0i}$. The resulting square roots have the required energy. Restrict our smooth tests to the cone and domain, take the terminal test zero and divide the integral identity by $|\Omega|$ to get \eqref{weak}. See also \cite[Thm.~2.1]{ft}. We derive estimates directly from \eqref{weak} so they hold regardless of how the solution was obtained.

\subsection{Balance and class}
For a positive balanced reference $q$ (initially $r$), put
\[
 a_\alpha=(u/q)^\alpha,\quad J_e=k_eq^{\alpha_e},\quad
 \F=\sum_e J_e\Psi(a_{\alpha_e},a_{\beta_e}),\quad
 \Psi(x,y)=x\log(x/y)-x+y .
\]
Use the lower semicontinuous extension, in particular $\Psi(0,0)=0$ and $\Psi(x,0)=+\infty$ for $x>0$. Cancellation at each vertex gives
\begin{equation}\label{balance}
 Dh_q(u)R(u)=-\F(u)\quad(u>0),\qquad
 R(u)=\sum_e J_e\beta_e(a_{\alpha_e}-a_{\beta_e}).
\end{equation}
Both cancellations hold separately on each linkage (a connected component of the undirected complex graph). Every arrow has a return path, a property called \emph{weak reversibility}. Indeed, the set of complexes reachable from its head has no outgoing edge, so balance precludes an incoming edge from outside. Since $\Psi(x,y)\ge(\sqrt x-\sqrt y)^2$ by $s\log s-s+1\ge0$ at $s=\sqrt{x/y}$, we have $|R|\le C\sqrt{\F}$ on any fixed box. Call a nonnegative vector \emph{edge-equal} if activities agree along each edge.

Whenever the nonnegative class contains a positive point, minimize $h_r$ on it. Superlinearity makes sublevels compact even for $S=\R^N$. The segment to a positive point has derivative $-\infty$ at a boundary candidate. At the unique minimizer $q$, strict convexity and stationarity give $\log(q/r)\perp S$. Each edge rescales by the same factor at its endpoints, preserving balance and, by homogeneity of $\Psi$, the function $\F$. Conversely a positive zero in the class is edge-equal by \eqref{balance}. Hence $\log(u/q)\perp S$ and $\log(u/q)\cdot(u-q)=0$, forcing $u=q$.

\subsection{An entropy cutoff with a one-sided reaction bound}
A cutoff in $\sum_i u_i$ introduces a reaction term involving $\sum_i R_i(u)$, whose sign is uncontrolled. A positive conservation law would give a weighted sum for which this term vanishes. Instead we cut off in relative entropy. By \eqref{balance}, the reaction decreases entropy and hence increases a decreasing function of entropy. A small shift keeps the logarithms finite at zero. We first quantify the error due to this shift.

Write
\[
 F=\sum_i|p_i|^2,\quad \B=\av{F+\F},\qquad
 \D=4\sum_i\av{p_i\cdot A_i p_i}+\av{\F}.
\]
The budgets $\B$ and $\D$ are comparable. A spatial bump equal to one near $\overline\Omega$ in \eqref{weak} gives the absolutely continuous primitive
\begin{equation}\label{average}
 \frac{\mathrm d}{\mathrm dt}\av{f(u)}
 =\Big\langle Df R-\sum_{ij}f_{ij}g_i\cdot A_jg_j\Big\rangle
\end{equation}
starting at $\av{f(u_0)}$. On fixed derivative supports the integrand costs at most $C_f(1+F)$. For any countable family of admissible tests we use a common full-measure set of \emph{regular times}. At such times $\sqrt{u_i(t)}\in H^1(\Omega)$ for each $i$ and all the averages agree with their absolutely continuous primitives in \eqref{average}. We may shrink this set for countably many limiting sequences. At time zero we always use the prescribed trace.

Set $h=h_r(u+\epsilon\1)$, $0<\epsilon<1$. For large $H$, on $h\le2H$,
\begin{equation}\label{box}
 \sum_i u_i\le K_H=CH/\log H,\qquad
 \sum_i u_i\log^2((u_i+\epsilon)/r_i)\le CH\log H.
\end{equation}
For the first inequality split at $\sqrt H$. Above it the entropy per unit grows at least as $c\log H$. For the second use boundedness of $x\log^2(x/r_i)$ near zero and pay one large logarithm by entropy. By \eqref{balance} and local Lipschitz continuity,
\[
 Dh\,R(u)=-\F(u+\epsilon\1)+O_H(\epsilon(1+|\log\epsilon|)).
\]
Choose $\epsilon_H\le H^{-1}$ making the error at most one. With $\chi$ smooth nonincreasing, one up to 1 and zero from 2, take $X=\chi(h/H)$ at this shift. Then $DX\,R\ge-C/H$. Writing $\mathcal L f=\sum f_{ij}g_i\cdot A_jg_j$, we have
\begin{equation}\label{shell}
 |\nabla X|^2+\Big|\sum X_i A_i g_i\Big|^2+|\mathcal L X|
 \le C\frac{\log H}{H}F\1_{\{H\le h\le2H\}} .
\end{equation}
Indeed both first derivatives are controlled by Cauchy--Schwarz and \eqref{box}. In the second derivative the outer product uses the same bound and the diagonal uses $u_i/(u_i+\epsilon_H)\le1$.

\begin{prop}\label{energy}
At regular endpoints including the initial trace, with $E_r=\av{h_r(u)}$,
\[
 E_r(t)+\int_a^t\D\le E_r(a),\qquad m(t)-m_0\in S .
\]
The same holds with reference $q$ whenever it exists.
\end{prop}
\paragraph{Scope.}
The Lean proof \leanname{spatialEnergy} derives the entropy inequality and compatibility from the test identity and square-root regularity. Both endpoints must belong to a common set of regular times, which includes the initial trace.
\begin{proof}
Vary the shift independently and use $\Phi_M(h)$ in \eqref{average}, where $\Phi_M(0)=0$ and
$\Phi'_M(s)=\chi(1+\log\log(e+s)-\log\log(e+M))$.
At fixed $M$ the derivative support on the cone is bounded. The adverse curvature term costs $CF\1_{\{h\ge M\}}$ by \eqref{box} at scale $h$ and $|\Phi''_M|\le C/((e+h)\log(e+h))$. The nonnegative diffusion term on the left is
$4\Phi'_M\sum_i u_i(p_i\cdot A_i p_i)/(u_i+\epsilon)$.
Send $\epsilon$ to zero first. The compact reaction error disappears. Fatou applies to both nonnegative contributions by lower semicontinuity and the Sobolev level-set property $p_i=0$ almost everywhere on $\{u_i=0\}$. Endpoints converge by bounded convergence. The error has upper limit bounded in integral by $CF\1_{\{h_r(u)\ge M\}}$. Let $M\to\infty$ on each finite interval. Since $F$ is integrable on finite cylinders, dominated convergence removes the error. Use Fatou and $\Phi_M(s)\le s$, first from zero and then at regular restarts.

For $\lambda>0$,
\begin{equation}\label{dual}
 \lambda u_i\le h_{r_i}(u_i)+r_i(e^\lambda-1).
\end{equation}
Thus means are bounded and the concentrations uniformly integrable on regular slices, by choosing $\lambda$ large before making a set small. For each $v$ in a basis of $S^\perp$ test $(K\pm v\cdot u)X$ with $K=\norm v_\infty K_H$. This makes both affine factors nonnegative on the support of $X$ by \eqref{box}. The linear reaction vanishes and the cutoff reaction is bounded below by $-2KC/H$. By \eqref{shell} the diffusion error on the escaping shell is at most
$C_v(K_H\log H/H+\sqrt{K_H\log H/H})F$.
The coefficient stays bounded as $H$ grows. It is the shell indicator that tends to zero almost everywhere, so the integral vanishes by dominated convergence. Consequently
\[
 \pm[\av{Xv\cdot u}]_0^t\ge K\av{1-X(t)}-K\av{1-X(0)}-o(1).
\]
Drop the first term on the right. The second is $O(1/\log H)$ by Markov's inequality and $h_r(u_0+\epsilon_H\1)\le C(1+h_r(u_0))$. Endpoint domination and both signs prove the class equations. For full span these are vacuous. Changing to $q$ alters entropy by a constant on the class.
\end{proof}

\subsection{Continuity in time}
For smooth compactly supported $f$, $v=f(u)$ satisfies $v_t=\operatorname{div}G+c$ with weak zero flux, where $G=\sum_i f_i A_i g_i-bv$ and $c=Df R-\mathcal L f$. On finite cylinders $v$ is bounded in value and in $L^2_t H^1_x$, $G\in L^2$ and $c\in L^1$. Reflect $v$ evenly and $G,c$ oddly across $t=0$. The initial trace terms from the two sides cancel in the weak identity. On a compact time interval mollify in time using a slightly larger interval. For differences $w,W,d$ of two mollifications of $v,G,c$, testing with $w$ gives
\[
 \operatorname{osc}_t\norm{w(t)}_2^2
 \le 2\norm{\nabla w}_{L^2_{t,x}}\norm W_{L^2_{t,x}}
       +4\norm v_\infty\norm d_{L^1_{t,x}} .
\]
Indeed the smoothed time derivative is in $L^2_x$, and the bounded approximation described after \eqref{weak} permits this test even against the $L^1$ source. Both the right side and the time integral of $\norm w_2^2$ tend to zero. The uniform $L^2$ limit has trace $f(u_0)$ by \eqref{weak}. Take $f=u_i\chi(\sum u_j/H)$. By \eqref{dual} the $L^1$ tails vanish uniformly on regular slices and at zero. Since regular times are dense, the same bound on differences of continuous truncations holds throughout $[0,T]$. Thus the truncations are Cauchy in $C([0,T];L^1(\Omega))$. Their limit is the asserted unique representative. At exceptional times entropy upper bounds pass by lower semicontinuity. Continuity also gives the trace of every compact test at any restart by composition. Uniqueness here refers only to the representative of a given solution.

\subsection{Spatial presence and reaction closure}
Two questions arise for initially segregated data. Can a species occupy only part of the domain for a positive interval of time? Can it stay absent while a reaction producing it has all its inputs? The same test answers both. We approximate the indicator of presence by a concave logarithm. Its curvature controls spatial variation, while its large slope at zero detects production into an absent species.

Write $R_i=P_i-Q_i$ by separating positive and negative net increments. On the cutoff box $Q_i\le C_H u_i$. Put $y=u_i$, $L=\log(1+K_H/\delta)\ge1$ and $g(y)=\log(1+y/\delta)/L$. On the support of $X$ we have $0\le g\le1$ and $-g''=L(g')^2$. In \eqref{average} use $X^2g$. The mixed term has absolute value at most
\[
 \tfrac12 d_- L X^2|\nabla g|^2+
 \frac{2}{d_-L}\Big|A_i\nabla X+\sum_j X_j A_jg_j\Big|^2.
\]
Absorb the first part by the good curvature. For $0\le a<t\le T$ we obtain
\begin{equation}\label{presence}
\begin{aligned}
 [\av{X^2g}]_a^t\ge{}&
 \frac{d_- L}{2}\int_a^t\av{X^2|\nabla g|^2}
 +\int_a^t\Big\langle\frac{X^2P_i}{L(y+\delta)}\Big\rangle\\
 &-C_HT/L-CT/H-C\frac{\log H}{H}\int_a^t\av F .
\end{aligned}
\end{equation}
The constants at fixed $H$ do not depend on $\delta$. Poincaré applied to $Xg$, using \eqref{shell} and \eqref{presence}, gives
\begin{equation}\label{variance}
 \int_a^T\Var(Xg)\le C_{H,T}/L+C\frac{\log H}{H}\int_a^T\av F ,
\end{equation}
where the constants may use the initial entropy budget. First send $\delta\downarrow0$, then $H\to\infty$. By bounded convergence the indicator of presence is spatially constant on almost every positive slice. Its average cannot decrease between regular times by \eqref{presence}, also from the initial slice. Thus a positive initial mean suffices even for spatially separated supports. On $y=0$ the production multiplier is $1/(\delta L)$, so \eqref{presence} forces $X^2P_i=0$ there almost everywhere for each $H$. Exhaustion gives $P_i=0$ there.

Starting from species with positive initial mean, adjoin the targets of every arrow whose source support is already present, including the empty source. The preceding production test shows that almost every positive slice contains this closure. A proper closed set has a siphon as complement, and no absent siphon can be entered by the closure procedure. Hence the closure is full exactly under the condition in Theorem~\ref{main}. Small successive positive extents along enabled arrows then give a positive point of $m_0+S$ by preserving already positive coordinates.

If closure is proper, weak reversibility ensures that arrows supported on the closed face form entire linkages. Their restricted reference remains balanced. For \eqref{pde} apply the existence result above there and extend by zeros, since all discarded source monomials vanish. For an empty closure use zero. For the tensor version the same argument uses Fischer's hypotheses with the stated bounded tensors and tangent common drift. In his formulation the transport terms combine by integrating $b\cdot\nabla(\sum u_i f_i-f)$ against the space-time test, using tangency and zero divergence. This gives exactly \eqref{weak}. In particular a positive compatible equilibrium alone does not guarantee its selection, as $A\rightleftharpoons 2A$ from zero shows.
\section{A barrier on intervals specified by the means}\label{local}
Suppose a possible limit $z_*\in(q+S)\cap[0,\infty)^N$ is edge-equal and has a nonempty zero set $A$. We call $z_*$ a witness for this face. The other indices are called residents. Write $\sigma(v)=\sum_{i\in A}v_i$ and $s=\sigma(m)$. Precisely the complexes touching $A$ have zero activity at $z_*$. No edge joins such a complex to a disjoint one. This incidence property includes edges at the zero complex.

\newpage
\begin{prop}[Local boundary estimate]\label{bar}
Fix $B>0$ and $0<2\kappa\le1/(B+1)$, so $B<1/(2\kappa)$. There are $s_*,\delta_*,C>0$ and bounded functionals $G_\delta$ indexed by a regularization parameter $0<\delta\le\delta_*$, called the \emph{cap}. The choices depend only on the chemistry, $q,A,B,\kappa$, the domain and the ellipticity bounds. The \emph{tube} consists of nonnegative means satisfying
\[
 m_i\le B,\quad m_i\ge2\kappa\ (i\notin A),\qquad s<s_* .
\]
\begin{enumerate}
\item Let the solution have a.e. positive concentrations at regular times, compatible means and integrable $\B$. If its means lie in the tube almost everywhere on a finite interval $[a,b]$ with regular endpoints, then
\begin{equation}\label{budget}
 G_\delta(u(a))\le G_\delta(u(b))+C\int_a^b\B(t)\dd t .
\end{equation}
The same set of regular endpoints works for any countable collection of caps.
\item Each fixed-cap functional is continuous under $L^1$ convergence to a constant. At edge-equal constants in the tube it vanishes for $s=0$ and is strictly positive for $s>0$.
\item For an a.e. positive profile, $G_\delta\to\av{\theta}^k$ as $\delta\downarrow0$, where $\theta$ is a compact physical cutoff equal to one on a neighborhood of the tube and $k$ is the number of terminal groups. The \emph{plateau} is the set $\{\theta=1\}$. On the \emph{product plateau} all $k$ sampled concentration vectors lie in this set. The main normalized integrand is nonnegative and tends uniformly to one on compact positive subsets of the product plateau. The remaining term is uniformly $O((1+|\log\delta|)^{-1})$.
\end{enumerate}
\end{prop}

\paragraph{How the barrier excludes a face.}
Suppose that $G_\delta$ is bounded below by a positive number at the start of an interval in the tube and nearly zero at its end. By \eqref{budget} the solution must have dissipated a definite amount on that interval. The constant is independent of $\delta$, so we may choose the cap to suit the starting profile. This is the only direction of change we need to control. Readers interested first in the argument for uniform attraction can go directly to Section~\ref{family} with these three conclusions.

\paragraph{Scope.}
The Lean proof \leanname{boundary_estimate} constructs the caps for the local tube, including the estimates at its endpoints. It needs no bound on the whole compatibility class.

We derive the estimate from the local computations in the proof of \BB\ Proposition 1.4. The graph, selector and signed reaction comparison come from \BB. We show where a bound on actual means replaces a bound on the entire compatibility class, extend the diffusion estimate to spatial tensors, and keep the constants common to all trajectories. Appendix~\ref{dep} lists the dependencies.

\subsection{The two scales and the cost}
Take $M_*=(\sqrt{1/\kappa}+1)^2$. Thus $\sqrt{M_*}-\sqrt{m_i}\ge1$ whenever $m_i\le1/\kappa$. Use an enlarged positive resident box, for example $[\kappa/2,M_*+2]$ in each resident coordinate. After the local choices below take a squared smooth cutoff $\theta$ between zero and one, supported in this box with $\sigma<S_0$ for small fixed $S_0$. It equals one when $\sigma<S_0/2$, all residents exceed $\kappa$, and every coordinate is below $M_*$. There is no resident condition when $A$ is the whole set. A \emph{slot} holds the full vector of concentrations at one spatial point. For $k$ such vectors $v_j\in[0,\infty)^N$, measure their reaction dissipation and departure from the mean together by
\begin{align}
 J&=\sum_{j=1}^k\Big(\F(v_j)+\sum_i(\sqrt{v_{ji}}-\sqrt{m_i})^2\Big),\nonumber\\
 r_0&=\min\{S_0/8,(\sqrt{2\kappa}-\sqrt{\kappa})^2/2,1/2\}.\label{margin}
\end{align}
For $s<r_0$ and $J\le r_0$ every slot lies on the plateau. Indeed $\sigma(v_j)\le2s+2J<S_0/2$. A low resident costs at least $2r_0$, and reaching $M_*$ costs at least one since $m_i\le1/\kappa$. This first use of the ceiling involves only the actual mean. The primary comparison will require the stronger $J\le c_0s$.

We now recall the construction of \BB\ Sections 2--4 to identify what determines $k$ and which constants use the resident box. Project complexes onto $A$ and call departures from a projected singleton unary. As in \BB\ Proposition 2.1 choose successive disjoint minimal nonempty groups such that every unary departure from a member produces a member of its group. The full set works initially by incidence. Designate one such product in each departure. Minimality gives strongly connected designated chains, since a proper sink component would itself qualify. Other products are extras. Remaining labels are donors. They have finite trees ending in terminal groups, since repeatedly adjoining labels with a departure entirely into the already included set cannot leave a nonempty remainder.

Use the local stationary probabilities $\pi_i$ of the designated chains. The rates include the actual resident factors. On the enlarged box $\pi_i$ are smooth and uniformly positive. Write $X_g$ for a group total and $b_i$ for a donor value. The unary donor matrix and terminal output matrix of \BB\ Section 2 give the shifted donor matrix $A'$ of Proposition 2.2 there, its nonnegative inverse $N_d=(-A')^{-1}$ and yield matrix $\Lambda=T_d N_d$ for terminal output $T_d$. Mark groups with extras and the controlled donor sets of that construction. These choices use only the graph, balance, incidence and the compact resident box. In particular (3)--(4) of \BB\ compare $\sqrt{u_i/\pi_i}$ to $\sqrt{X_g}$ within $C\sqrt{\F}$ and give total donor mass $O(\sigma^2+\F)$ at small physical missing sum.

The reason for sampling several points is diffusion. If two groups share a spatial variable, a mixed second derivative can have the wrong sign when the diffusivities differ. Sampling one point independently for each group separates those derivatives. For a spatially constant profile, sampling at different points gives the same vector every time. Crucially, the entire vector in a slot stays together when evaluating a reaction rate.

Take one independent physical point for each group. In slot $g$ draw member $i$ with probability $\pi_i$ and use $y_g=u_i/\pi_i$. All donors and resident factors for this row are read at that same point. Let $t_*=\sum_g y_g$, $\ell_*=\log(1/t_*)$. Use the concave selector $\mathcal G$ of \BB\ Theorem 3.1 with the finite yield and linkage comparisons specified there. Given samples and members, draw a common scale $a$ with the smooth rescaled density of \BB\ Definition 4.1 on $(t_*,2t_*)$. Draw local length vectors $L$ from the smooth resident patches with $A'L\le-\1$. For $\lambda_i=\Lambda_{gi}>0$ set
\[
 c_i=\min(b_i,B_c L_i a^2),\quad h_i=\min(c_i,K_c L_i a y_g),\quad
 j_i=\frac{c_i-h_i}{P aL_i},\qquad
 Y_g=y_g+\sum_i(\lambda_i h_i+n_i j_i)
\]
with independent Poisson counts of means $P a\lambda_i L_i$ in each slot. The purpose of these auxiliary draws is to split the credit for a donor between a deterministic contribution and a random jump. The split preserves its mean because $\E(n_i j_i)=\lambda_i(c_i-h_i)$ conditional on the scale and patches. Thus the expected increment of $Y_g$ above $y_g$ is $\sum_i\lambda_i c_i$. Average over auxiliary draws \emph{before} applying the outer function:
\begin{equation}\label{outer}
 H=\E\mathcal G(Y)+4\ell_*\sum_{g\ {\rm controlled}}\E Y_g,\qquad
 V=-2\arsinh\sqrt{H/\delta}.
\end{equation}
By \BB\ Section 4, $H\asymp t_*\log(1/t_*)$ at small positive totals, and $H=V=0$ at zero by continuity.

At one point use the correction of \BB\ Definition 4.2, with $\psi$ a smoothed positive part whose derivative increases from zero to one on $[0,1]$ and which vanishes on the negative half-line:
\[
 f_j(v)=\psi\Big(\sum_g\Lambda_{gj}\log\frac1{X_g+v}
                  -\log\frac1v-K_c'\log\frac1{\sigma}\Big),\qquad
 U=\sum_i b_i\sum_j(N_d)_{ji}f_j(b_i).
\]
Here $K_c'$ is the large correction constant of that definition. Zero summands extend by continuity. Write $\E_*$ for the uniform permutation of whole slots followed by the member average, including the dependence of weights on residents. With $L_\delta=1+|\log\delta|$ set
\[
 \Phi_\delta=\E_*\Big[V\prod_j\theta(v_j)\Big]+
 \frac1k\sum_j\theta(v_j)U(v_j),\qquad
 G_\delta=-L_\delta^{-1}\int_{\Omega^k}\Phi_\delta\dd\mu^k .
\]
Here $\mu$ is normalized volume and $v_j=u(x_j)$. Terms outside their respective supports are zero. The one-point term survives even if some other slot is outside its cutoff.

\subsection{Reaction and diffusion estimates}
Let $P_\delta$ denote the directional derivative of the combined $\Phi_\delta$ along $(R(v_j))_j$. Each monomial uses its whole local vector. We claim on positive samples
\begin{equation}\label{signed}
 P_\delta\le C L_\delta J .
\end{equation}
Keep the order in \BB\ Section 9.3. After the resident boxes and donor trees fix the comparison list and selector, correction, patches and exchange shares, reserve and spread parameters, then jump amplitudes and the large-column threshold. Shrink the physical support as needed, then choose $c_0\le1$, $s_*<r_0$ and finally the cap bound. These choices involve no time integral.

On $J\le c_0s$, \eqref{margin} gives a common plateau. Each $\sqrt{\sigma(v_j)}$ is within $\sqrt J$ of $\sqrt s$. The donor mass of the mean is $O(s^2+J)$ by comparison with any slot. The vector of selected roots differs from the roots of mean group totals by $O(\sqrt J)$ by the member estimate and the reverse triangle inequality within each group. Thus $t_*\asymp s$ uniformly in all assignments for small $c_0,s_*$. This supplies exactly the primary event of \BB\ Section 8. Apply the signed comparison concluded in Section 9.3 there. The exchange of Lemma 6.1 absorbs the centered probability derivative and the designated shares in the donor and linkage estimates. The separated and comparable alternatives of Propositions 9.1 and 9.2 retain the same common permutation average. With $T_s=\log(1/s)$ and $W_0=[sT_s(\delta+sT_s)]^{-1/2}$, $W_0\ge1/(\delta+sT_s)$ and $sW_0\le1/T_s$ absorb the forcing and selective terms of the correction (12) there. The resulting upper bound is $CJ$ for the combined derivative. This invokes the final allocation of exchange in \BB\ only once.

On $J>c_0s$ every $\sigma(v_j)\le2(1+c_0^{-1})J$. Apply the complement calculation of \BB\ Section 10. On the product support $t_*\le CJ$, the donor estimates (10)--(11) there charge exchange with the same product cutoff, each adverse high-order loss retains a spare missing factor, and the resident contribution costs $O(t_*)$. At each contributing correction slot, a high source $m_e=O(\sigma^2)$ costs $O(\sigma)$ after the logarithm. For extra production into an active donor, $b_i\le\sigma^4$. If $m_e\ge\sqrt{b_i}$ then $\log(1/b_i)\le2\log(m_e/b_i)$ and the incoming entropy term plus $Cm_e$ suffices. Otherwise $\sqrt{b_i}\log(1/b_i)=O(\sigma)$. These estimates apply without restricting the other slots. Differentiating the cutoff costs $CL_\delta$ only on a transition, where $J>r_0$. This proves \eqref{signed}.

\paragraph{Spatial tensors.}
For one slot, \BB\ Proposition 10.1, equation (15), gives for scalar diffusivities
\begin{equation}\label{scalar}
 \sum_{ij}\Phi_{ij}\xi_i d_j\xi_j\ge -C L_\delta\sum_i\xi_i^2/v_i .
\end{equation}
Here and below subscripts are derivatives within the slot. The estimate is independent of the primary event. At fixed scale only one selector argument varies there. The positive square from the outer curvature absorbs the mixed selected-coordinate terms. The zero, one and multiple count estimates control the root-weighted donor terms, the member prefactor cancels the mixed first slope from $u_i/\pi_i$, and $|\nabla\theta|^2\le C\theta$ controls cutoff terms. The correction uses \BB\ Proposition 7.1. These arguments use local coefficients only.

Take the finitely many corners of $[d_-/(2N),d_+]^N$. The construction preceding the diffusion estimate is independent of these entries. Intersect the smallness conditions for the interiors, then choose a common squared cutoff inside that intersection and take the largest of the finitely many constants, including its cutoff costs. The same choice works for the shifted-center estimate below. The left side of \eqref{scalar} is linear in the diffusivity vector. Taking convex combinations of the $2^N$ corners extends the bound to the box on a single full-measure set.

The matrices need not share eigenvectors. At a fixed space-time point choose, for each species $a=1,\ldots,N$, orthonormal eigenvectors $e_{a l}\in\R^n$ of $A_a$ with eigenvalues $\lambda_{a l}$, $l=1,\ldots,n$. Set
\[
 d_i^{a l}=d_-/(2N)+\1_{i=a}(\lambda_{a l}-d_-/2),\qquad
 \sum_{a,l}d_i^{a l}e_{a l}e_{a l}^{\top}=A_i.
\]
Each $d_i^{a l}$ belongs to $[d_-/(2N),d_+]$. The common baseline contributes $d_-I/2$ when summed over the $N$ bases, and the residual in basis $i$ contributes $A_i-d_-I/2$. Apply \eqref{scalar} with $\xi_i=e_{a l}\cdot g_i$ and sum. The left side becomes the tensor contraction. Since $\sum_{a,l}(e_{a l}\cdot g_i)^2=N|g_i|^2$, the right side is bounded below by $-4CN L_\delta F$. No simultaneous diagonalization or measurable choice of bases is needed.

\subsection{Passage to the weak identity}
Fix $\delta$. As in \BB\ Section 10 shift each rescaled member and donor input inward by $\tau>0$, and all missing coordinates in $U$ by $\tau$, keeping the physical cutoffs and actual member probabilities. On balls of radius $c\tau$ around nonnegative centers, with $c$ sufficiently small by the member floor, the shifted arguments dominate fixed multiples of the center inputs plus $\tau$. Thus the shifted weak Hessian estimate uses center weights in \eqref{scalar}. At zero the reconstructed gradient vanishes. Extend compactly outside the smaller enlargement. At fixed shift the kernels have locally Lipschitz first derivatives by the cap matching and density averaging of \BB\ Sections 5 and 10. Convolve with a nonnegative product mollifier of radius below $c\tau$ in each slot. The weak lower bound averages to the smooth bound, holding tensors fixed during convolution.

For a compact shifted kernel $K$ the smoothed value is
$\int K(y)\prod_j\varphi_j(v_j-y_j)\dd y$. Apply \eqref{average} to each factor at fixed centers. The primitives are measurable jointly in centers and time by the integral formula. Fubini gives endpoints agreeing with those primitives for almost all centers. The ordinary product rule and integration against $K$ give, for the smooth kernel $\Phi$,
\[
 \left[\int\Phi\dd\mu^k\right]_a^b=
 \int_a^b\!\int\sum_j\big(D_j\Phi\,R(v_j)-\mathcal L_j\Phi\big)\dd\mu^k\dd t .
\]
All interchanges at this stage have a bound $C_{\delta,\tau,\varphi}|K(y)|(1+\sum F_j)$ on finite intervals, since differentiated factors have compact support. Test the single-point correction separately and average it over slots. Keep the adverse diffusion bound and remove smoothing by uniform first derivative convergence at fixed shift.

The one-sided estimate in \BB\ Section 10 before shift removal reads
\[
 P_{\delta,\tau}\le C(\delta)\Big(1+\sum_j\F(v_j)\Big).
\]
The shifted exchange identity absorbs the centered weight derivative. The remaining adverse losses have their own physical factors bounded by shifted inputs. Resident and cutoff terms are bounded at fixed cap. For donor production the target activity is at most $Cb_i$, so the incoming directed cost controls the adverse source times $\log^+(1/b_i)$ up to a box constant. No large polynomial rate outside a contributing support enters. On the fixed interval positivity gives pointwise convergence almost everywhere. Replace $P_{\delta,\tau}$ from above by
$\max\{P_{\delta,\tau},CL_\delta J\}$. By \eqref{signed} this converges to $CL_\delta J$ and is dominated by the sum of the last two upper bounds. Endpoint values converge by bounded convergence. In fact
\begin{equation}\label{rootvar}
 \av{(\sqrt{u_i}-\sqrt{m_i})^2}\le2\Var(\sqrt{u_i})\le2C_P\av{|p_i|^2},
 \qquad \int J\dd\mu^k\le k(\av\F+2C_P\av F).
\end{equation}
The first inequality follows by expansion and $\av{\sqrt{u_i}}\le\sqrt{m_i}$, the second assertion by the marginals. Dividing by $L_\delta$ proves \eqref{budget} with a constant independent of $b-a$. This is why we removed the shift on a fixed interval. Integrating the additive constant in the shifted estimate would have left an error growing with the length of the interval. Countable shifts, radii and caps suffice.

\paragraph{Endpoint evaluations.}
At a spatially constant profile $z$ the slots lie on the diagonal $v_1=\cdots=v_k=z$. Here the ceiling enters a second time. In the tube every coordinate satisfies $z_i\le B<1/(2\kappa)$ and hence is at most $1/\kappa<M_*$. Enlarging the tube from floor $2\kappa$ to $\kappa$ and upper bound $1/(2\kappa)$ to $1/\kappa$ retains the required upper margin. At an edge-equal constant the edge defects vanish even at zero. By \BB\ Sections 2, 7 and 11 the marked concentrations vanish, donors total $O(s^2)$ and an active correction with $b_i>0$ would force $b_i$ bounded by a constant times the zero defect. Thus $U=0$. Every rescaled member equals its group total, including zero groups, so $t_*\ge s/2$ for small $s>0$. This uses no equality between the current zero set and $A$. Equation \eqref{outer} gives the claimed signs. The fixed-cap kernels extend continuously at zero by the bounds in \BB\ Section 4. Bounded continuity and convergence in probability of all slots give the asserted continuity.

On a positive slice, $-V/L_\delta\to1$ wherever the product cutoff is nonzero. The bound $|V|\le CL_\delta$ gives domination. On a compact positive part of the plateau all finitely many selections have $H$ uniformly separated from zero, so convergence is uniform there. The bounded one-point term disappears. This completes Proposition~\ref{bar}.\qed
\section{Uniform entry and exclusion of the boundary}\label{family}
We prove Theorem~\ref{uniform} first. This also gives the individual assertion without a separate compactness argument. The difficulty is that different solutions can spend their dissipation at very different times. We first obtain a lower bound in measure for each species on any fixed finite window. Then, if uniform attraction fails, we extract a sequence of growing intervals with little dissipation after a common starting time. The finite-window bound lets us choose one cap for all solutions at that time. A second, fixed cap handles solutions that leave the tube and later return.

\subsection{Why a seed is necessary}
Homogeneous solutions are admissible even with the stated transport. Nonnegative ODE solutions stay nonnegative by quasi-positivity. For positive data \eqref{balance} confines the solution to a compact entropy sublevel, on which $R_i\ge-Cu_i$ prevents finite-time loss of positivity. For nonnegative data use positive approximations, continuous dependence on each finite interval and a common compact sublevel. This also proves global existence and the entropy bound for those trajectories.

If \eqref{seed} fails, finiteness gives one siphon $Z$ with starting mass tending to zero. Constant initial profiles with the specified means have the required entropy. On their common sublevel every gain in $s_Z$ has a source factor from $Z$, so $\dot s_Z\le C_Z s_Z$. Until $s_Z$ reaches $s_Z(q)/2$ the error is at least $s_Z(q)/2$ in the sum of $L^1$ norms. For $0<s_Z(m_0)<s_Z(q)/2$ and $C_Z>0$ this lasts at least
\[
 C_Z^{-1}\log\frac{s_Z(q)}{2s_Z(m_0)}.
\]
With zero seed or no gains the obstruction is permanent. Conversely uniform entropy decay implies uniform $L^1$ decay by the scalar root inequality $h_a(x)\ge(\sqrt x-\sqrt a)^2$, Cauchy--Schwarz applied to the difference of squares and the mean bound. It remains to prove sufficiency for entropy.

\subsection{Finite windows}
Assume a common margin $\gamma_0>0$ in \eqref{seed}, choosing any finite positive margin if there are no siphons.
\begin{lemma}\label{window}
For every fixed $T>N+1$ and $\eta>0$ there is $b_*>0$ such that on $[N+1,T]$ every regular slice of every solution has $\mu\{u_i<b_*\}<\eta$ for each $i$.
\end{lemma}
\paragraph{Scope.}
The Lean proof \leanname{finiteWindow} gives thresholds common to the family on a fixed time interval. The later exclusion argument in \leanname{uniform_regular} supplies control for all sufficiently late regular times.
\begin{proof}
Initially mark the species of mean at least $\gamma_0/N$. Their closure is full, since its complement otherwise is a siphon of total mass below $\gamma_0$. Each marked coordinate exceeds a common $b_0>0$ on a set of measure at least $p_0>0$. Indeed discard the part below $\gamma_0/(4N)$ and use \eqref{dual} to remove a large-value tail of mass at most $\gamma_0/(4N)$, then divide the remaining mass by the upper cutoff.

Suppose a species has such an event at some regular $\tau\le j$, allowing the initial trace. Cut this event to bounded total concentration losing at most half its measure by the mean bound. Choose $H$ large and then $\delta$ small. On the retained part $X=1$ and $g\to1$ uniformly. Hence $\av{X^2g}(\tau)\ge p_0/4$. By \eqref{presence} we can ensure $\av{Xg}\ge\av{X^2g}\ge p_0/8$ on $[j,T]$, since $\int_0^T\av F$ has a common bound. On $u_i\le\delta$, $Xg\le\log(2)/L$. Once $\log(2)/L\le p_0/16$, this sublevel lies where $|Xg-\av{Xg}|\ge p_0/16$. By Chebyshev's inequality its space-time measure on $[j,T]$ is at most $(16/p_0)^2$ times the right side of \eqref{variance}. It can be made arbitrarily small uniformly, in the same order of choices.

For an enabled arrow at stage $j$, a union bound now gives a fixed positive fraction of $[j,j+1]\times\Omega$ where all its inputs exceed a common threshold and the total concentration is bounded. This includes an empty source. A new target $i$ is absent from the source, so $P_i\ge p>0$ there. Fix $H$ with $X=1$ there. By \eqref{presence} the production integral is bounded independently of small $\delta$, whereas on $u_i\le\delta$ its integrand there is at least $p/(2\delta L)$. Hence on a common positive fraction $u_i>\delta$ for some fixed $\delta$. Fubini supplies a regular seed slice by $j+1$. Repeat, taking minima over the finitely many possible seed sets and arrows. Each stage adds at least one species until closure is full, so by stage $N$ all species have the space-time bound.

Choose a regular slice in $[N,N+1]$ with all the bad measures as small as desired by that conclusion. Cut again to bounded total concentration and choose $H$ then $\delta$ to make each $\av{X^2g}$ arbitrarily close to one on this slice. Propagate by \eqref{presence}. Since $X^2g\le1$ and it is at most $\log(2)/L$ on $u_i\le\delta$, the assertion follows. The threshold can deteriorate with $T$.
\end{proof}

\subsection{A moving interval with small remaining dissipation}
If uniform decay fails, take solutions $u_n$ with regular $T_n\to\infty$ and $E_n(T_n)\ge e_*>0$. Exceptional violations can be moved to regular times by lower semicontinuity, reducing the tolerance. All preceding regular energies are at least $e_*$. At each integer $j$ pass diagonally to a limit $b(j)$ of $\int_0^j\B_n$. This is nondecreasing and uniformly bounded. Pass again so $T_n\ge n$ and $|\int_0^n\B_n-b(n)|<1/n$. Set $L_n=n$. For any fixed integer $A<L_n$,
\[
 \int_A^{L_n}\B_n\le b(\infty)-\int_0^A\B_n+1/n,\qquad
 b(\infty)=\lim_{j\to\infty}b(j)<\infty.
\]
The upper limit in $n$ is at most $b(\infty)-b(A)$. Thus
\begin{equation}\label{diagonal}
 \lim_{A\to\infty}\limsup_{n\to\infty}\int_A^{L_n}\B_n=0 .
\end{equation}
This truncation matters because dissipation can move to later times with $n$.

For any regular $t_n\to\infty$, $t_n\le L_n-1$, the next unit interval has vanishing budget. Choose regular $\tau_n$ there with $\B_n(\tau_n)\to0$. Extract means tending to $z$. By \eqref{rootvar} and Cauchy--Schwarz the profiles at $\tau_n$ converge in $L^1$ to $z$. Fatou on the continuous squared edge-root differences gives edge equality, and compatibility passes by closedness. The roots are bounded in $H^1$, so the Sobolev embedding gives uniform integrability of $u_i\log u_i$ on these slices. Since $\tau_n\le L_n\le T_n$, monotonicity gives $E_n(\tau_n)\ge e_*$. Hence $h_q(z)=\lim E_n(\tau_n)\ge e_*$. Every such $z$ is a boundary point.

We still need convergence at $t_n$, where dissipation need not be small. We transfer three bounded moments from $\tau_n$ back to $t_n$. For smooth compactly supported $f$, the variation of its averaged primitive on this interval is bounded by
\[
 C_f\int_{t_n}^{t_n+1}(\av F+\sqrt{\av\F})\dd t=o(1)
\]
by \eqref{average} and the compact-box bound after \eqref{balance}. Take $U=\sum u_i$, $\zeta=\chi(U/H)$ for one $H$ larger than the maximum sum on the mean box. Transfer the moments of $\zeta,\zeta u_i,(\zeta u_i)^2$ to $t_n$. Their limits are $1,z_i,z_i^2$, so $\zeta u_i\to z_i$ in $L^2$. For each $\lambda>0$,
\[
 \lambda\av{(1-\zeta)U}\le M+(e^\lambda-1)\sum_iq_i\av{1-\zeta}.
\]
Take the upper limit first, then $\lambda\to\infty$. This gives uncut $L^1$ convergence at $t_n$ without entropy continuity at such slices.

\subsection{Two caps suffice}
The set of all these limits, allowing subsequences, is nonempty and compact by the mean bound and diagonal selection. Choose a limit of inclusion-minimal support and denote its zero set by $Z$. We may now restrict to a smaller full-measure set of regular times adapted to the barrier caps for this face. Since this set is dense and the profiles are continuous in $L^1$, the set of limit points is unchanged. On limits with $s_Z=0$ the residents have a common positive floor by compactness and minimality. Thus for a sufficiently small missing mean and sufficiently late times in $[A,L_n-1]$ all residents exceed a fixed $2\kappa$ for large $n$. Otherwise take violating indices with $A\to\infty$, $s_Z\to0$ and use the limit property. Decrease $\kappa$ as required by Proposition~\ref{bar}.

Apply Proposition~\ref{bar} once to this face. Write $x(t)=s_Z(m(t))$ along each trajectory, suppressing the index $n$. Choose $0<\ell<h$ with $2h<s_*$ so small that, for sufficiently large $A$ and $n$,
\[
 t\in[A,L_n-1]\quad\text{and}\quad x(t)\le 2h
 \quad\Longrightarrow\quad m(t)\ \text{lies in the tube}.
\]
The trajectory may leave the tube. We will use \eqref{budget} only on intervals where the implication keeps it inside.

\paragraph{A fixed cap for returns.}
Fix an admissible $\delta_0$. The limits $z$ with $s_Z(z)\in[\ell/2,2h]$ form a compact set of edge-equal constants in the tube. On this set $G_{\delta_0}$ has a strictly positive minimum by Proposition~\ref{bar}(2). By fixed-cap continuity, $G_{\delta_0}\ge g_0>0$ on all sufficiently late regular visits to $[\ell,h]$. Otherwise a violating subsequence would converge to a point of that set. If the set is empty, such visits eventually cease.

\paragraph{A common cap for stays.}
Every limit with $s_Z(z)\le\ell$ lies in the interior of the plateau relative to the nonnegative cone. Thus at sufficiently late regular times with $x<\ell$, the probability that all $k$ samples lie on the plateau exceeds $7/8$. Indeed, along any contradicting subsequence, $L^1$ convergence to such a constant would force the probability to tend to one.

Fix $0<\eta<\min(g_0,1/4)$, taking any positive $g_0$ for a vacuous strip. Choose $A>N+1$ large enough that for all large $n$ the tube implication and both late-time bounds above hold on $[A,L_n-1]$ whenever their respective hypotheses apply. By \eqref{diagonal} we can also require $C\int_A^{L_n}\B_n<\eta/2$ for all large $n$. Along a subsequence take regular $b_n\to\infty$ in $[A+2,L_n-1]$ converging in profile to the selected face point. Choose regular $a_n\in[A,A+1]$. Lemma~\ref{window} and a union bound ensure probability above $7/8$ that all species in all slots exceed a single $b_*>0$ there. If $x(a_n)<\ell$ the intersection with the plateau has probability above $3/4$. On this compact positive event the normalized outer contribution tends uniformly to one, and it is nonnegative elsewhere. The bounded correction divided by $L_\delta$ tends uniformly to zero. We may therefore fix one cap $\delta_1$ with $G_{\delta_1}(u_n(a_n))\ge1/4$ whenever $x(a_n)<\ell$. It may depend on $A$, and is independent of $n$. Choose it from a countable sequence.

\begin{figure}[ht]
\centering\includegraphics[width=.94\linewidth]{figures/returns.pdf}
\caption{Missing mean along two schematic trajectories. The labels $a,b,c$ denote $a_n,b_n,c_n$. Dashed segments show the intervals used in \eqref{budget}. A stay uses the cap chosen after the early window. A return uses the fixed gap in the shaded strip.}\label{return}
\end{figure}

At $b_n$ both fixed-cap values tend to zero. For large $n$ we have $x(b_n)<\ell$. The two cases in Figure~\ref{return} now exhaust the possibilities.
\begin{description}
\item[Stay.] If $x<h$ throughout $[a_n,b_n]$, the mean stays in the tube on the whole interval. Apply \eqref{budget} from $a_n$ using $\delta_1$ if $x(a_n)<\ell$, and $\delta_0$ if $\ell\le x(a_n)<h$.
\item[Return.] Otherwise consider the last time in $[a_n,b_n]$ with $x\ge h$. By continuity there is a regular time $c_n$ after it and before $b_n$ with $\ell<x(c_n)<h$. On $[c_n,b_n]$ the mean stays in the tube. Apply \eqref{budget} there with $\delta_0$.
\end{description}
In either case the starting value is at least $\eta$, while the final value and the integrated error are each below $\eta/2$. This contradicts \eqref{budget} and proves Theorem~\ref{uniform}.

\paragraph{Individual solutions and consequences.}
A single seeded initial mean has a positive margin and selects $q$ by Section~\ref{sol}. Apply Theorem~\ref{uniform} to that singleton with its actual entropy budget. For general data the finitely many presence indicators on the regular set are nondecreasing, hence eventually constant. Restart on a regular slice after stabilization. Production closure gives a closed active face. The inactive gradients vanish and tests on the face extend by multiplying by a bump equal to one near zero in the inactive coordinates. The trace at restart follows from continuity and \eqref{weak} by time cutoff. Apply the seeded result there using the active stoichiometric span at restart. An empty active set gives the zero limit. This proves Theorem~\ref{main} without asserting a common eventual support for all evolutions.

\paragraph{Classical solutions and the homogeneous ODE.}
For smooth strictly positive compatible data any global classical solution of \eqref{pde} on a smooth domain is bounded on each finite closed interval. Scalar comparison with the initial minimum times $e^{-C_Tt}$ keeps it positive there, by the own-factor loss bound up to first contact. Integration by parts supplies \eqref{weak} and the roots have finite local energy. This gives ordinary $L^1$ convergence, including the globally bounded case asked in \cite{aim}. For positive ODE data, lift the global solution constructed above to a spatial constant on a ball. Its root gradients vanish and the time chain rule gives \eqref{weak}. This proves ODE attraction directly. For a different approach see~\cite{crac}.
\section{The slow spectrum and its sharp envelope}\label{spectral}
Return to \eqref{pde} with seeded data. We now ask how fast a solution converges once it is close to equilibrium. Choose coordinates adapted to the entropy. Put $Q=\diag(q)$. Since $D^2 h_q(q)=Q^{-1}$, the quadratic part of $h_q(u)$ is half the squared Euclidean norm of $Q^{-1/2}(u-q)$. In these coordinates the admissible mean perturbations lie in $K=Q^{-1/2}S$. Define
\[
 r_e=Q^{-1/2}(\beta_e-\alpha_e),\qquad
 G=\sum_e J_e r_e r_e^\top,\qquad A=Q^{-1/2}R'(q)Q^{1/2}.
\]
Then $A=\sum_e J_e r_e\alpha_e^\top Q^{-1/2}$ and
\begin{equation}\label{matrix}
 A+A^\top=-G,\qquad \operatorname{im}A\subset K,\qquad A K^\perp=0 .
\end{equation}
Indeed, balance at each vertex gives the cancellation
\[
 Q^{1/2}(A+A^\top+G)Q^{1/2}
 =\sum_e J_e(\beta_e\beta_e^\top-\alpha_e\alpha_e^\top)=0.
\] For the last identity the scalar $\alpha^\top Q^{-1/2}w$ is constant on each linkage when $w\in K^\perp$. The kernel of $G$ is precisely $K^\perp$.

Let $\phi_j$ be a real orthonormal Neumann eigenbasis for normalized volume, with $\phi_0=1$, $0=\mu_0<\mu_1\le\cdots$, counting multiplicities. This uses the closed $H^1$ form and compact embedding. Each $\phi_j$ is bounded. For instance the Neumann heat kernel bound on bounded Lipschitz domains \cite{heat} maps $L^2$ into $L^\infty$ at fixed positive time, and the heat flow multiplies $\phi_j$ by a nonzero scalar. Put
\[
 B_0=A|_K,\quad B_j=A-\mu_jD\quad(j\ge1),\qquad
 \rho=\min_j\min_{\lambda\in\spec B_j}(-\Re\lambda).
\]
Omit the constant block when $K=0$. By \eqref{matrix} its symmetric part is strictly negative on $K$; on the other blocks the decay exponent is at least $\mu_j d_{\min}$, $d_{\min}=\min_i d_i$. Thus $\rho>0$ and it suffices to inspect finitely many blocks, stopping when the lower bound for all remaining blocks exceeds the current minimum. Write $p$ for the largest Jordan block size on the line $\Re\lambda=-\rho$.

\begin{theorem}[Leading band]\label{rate}
For the continuous representative of every seeded solution of \eqref{pde},
\begin{equation}\label{envelope}
 \norm{u(t)-q}_1\le C(1+t)^{p-1}e^{-\rho t},\qquad
 E(t)\le C(1+t)^{2p-2}e^{-2\rho t}.
\end{equation}
Choose $J$ with $r=\mu_{J+1}d_{\min}>\rho$. Write $B=\bigoplus_{j=0}^J B_j$ and $\I$ for reconstruction from these orthonormal mode coordinates. Let $B_s$ be the restriction to the real slow subspace (generalized eigenspaces on $\Re\lambda=-\rho$, combining conjugates). For some $c_s$ in that space and $\eps>0$,
\begin{align}
 u(t)&=q+Q^{1/2}\I e^{B_s t}c_s+O_{L^1}(e^{-(\rho+\eps)t}),\label{profile}\\
 E(t)&=\tfrac12|e^{B_s t}c_s|^2+O(e^{-(2\rho+\eps)t}).\label{profE}
\end{align}
The norm in \eqref{profE} is inherited from the orthonormal mode coordinates, so $|e^{B_s t}c_s|=\norm{\I e^{B_s t}c_s}_2$. Bounds are uniform for the families in Theorem~\ref{uniform} with a common positive margin. The coefficient may vanish. For each fixed system and $q$, suitable arbitrarily small positive compatible perturbations attain the order in \eqref{envelope}.
\end{theorem}

The proof separates two kinds of information. The entropy inequality gives an initial exponential estimate, but it sees only the symmetric part of the linearization. To recover the effect of directed reactions, we follow finitely many Neumann modes. The entropy left after subtracting their quadratic contribution controls the error in the resulting profile.

\paragraph{Scope.}
The Lean proofs \leanname{sharp_envelope}, \leanname{expansion_family} and \leanname{sharp_attainment} give the bounds, the two expansions and examples attaining the order. They construct a Neumann basis and a finite set containing the slow modes. The index in the code is $p-1$. For general diffusion tensors, \leanname{tensor_exponential} gives an upper bound using the ellipticity floor.

\subsection{What the static entropy quotient measures}
Let $z=\sqrt u-\sqrt q$ componentwise and $\theta=\eta_*/2$. On the whole cone,
\begin{equation}\label{taylor}
 |z|^2\le h_q(u)\le2|z|^2+C|z|^{2+\eta_*},\qquad
 \F(u)\ge2z^\top Gz-C|z|^{2+\eta_*}.
\end{equation}
Near $q$ use Taylor's formula. The linear part of the edge activity difference is $-2r_e\cdot z$ and the quadratic part of $\Psi$ is half its square. Outside this neighborhood use the root bound, entropy growth and nonnegativity of $\F$. Define
\[
 \lambda_*=\min\{\lambda_{\min}(G|_K),\lambda_{\min}(G+2\mu_1D)\}
\]
with the same omission convention. For compatible profiles with $E\le1$,
\begin{equation}\label{sym}
 \D\ge\lambda_* E-CE^{1+\theta}.
\end{equation}
Indeed if $\D\le C_0 E$ for fixed $C_0\ge\lambda_*$ then $\norm z_{H^1}^2\le CE$, so the integrated remainders in \eqref{taylor} are $O(E^{1+\theta})$. Since $u-q=2Q^{1/2}z+z^{\odot2}$, compatibility gives
$2\av z+Q^{-1/2}\av{z^{\odot2}}\in K$ with componentwise square, so $\dist(\av z,K)=O(E)$. Split the mean and apply Poincaré to the fluctuation in
$4\sum d_i\av{|\nabla z_i|^2}+2\av{z^\top Gz}$.
This gives at least $2\lambda_*\norm z_2^2-O(E^2)$, proving \eqref{sym}. For larger $\D$ it is immediate. The limiting infimum of $\D/E$ as $0<E\downarrow0$ is exactly $\lambda_*$. Use $u=q+2\epsilon Q^{1/2}\phi_j w$ with a minimizing unit vector for $j=0$ on $K$ or $j=1$ on the full space. These bounded perturbations are positive for small $\epsilon$, and Taylor expansion gives the two quotient limits.

Use the nonincreasing version of entropy given by the interval inequality, so $\mathrm dE+\D\dd t\le0$ as measures, allowing downward jumps. On the small tail guaranteed by Theorem~\ref{uniform}, \eqref{sym} first gives decay at exponent $\lambda_*/2$. Thus $E^\theta$ is integrable there. Integrating with coefficient $\lambda_*-CE^\theta$ now gives $E=O(e^{-\lambda_*t})$. All upper estimates pass to the continuous profile by lower semicontinuity. The same argument with $d_- I$ in place of $D$ proves an exponential upper bound for the tensor and transport setting. We make no modal assertion there. In detailed balance $A=-G/2$ by pairing reverse edges, giving $\lambda_*=2\rho$ and $p=1$. Section~\ref{example} exhibits strict inequality for a directed network.

\subsection{Testing modes without integrating the uncut reaction}
The uncut reaction may fail to be integrable, so we project a bounded function that agrees with the perturbation near equilibrium. Explicitly,
\[
 \Pi f=\I^* f=\big(P_K\av f,\av{f\phi_1},\ldots,\av{f\phi_J}\big),
\]
where $P_K$ denotes orthogonal projection onto $K$. Take $\chi_0$ smooth compactly supported, identically one near $q$, and set $f=\chi_0 Q^{-1/2}(u-q)$, $Y=\Pi f$. We claim
\begin{equation}\label{mode}
 Y'=BY+e,\qquad |Y|\le C\sqrt E,\qquad |e|\le C(E+\av F)
 \quad\text{a.e.}
\end{equation}
Indeed $|f-2z|\le C|z|^2$ and $|f-Q^{-1/2}(u-q)|\le Ch_q(u)$ by expansion near $q$ and separation elsewhere. Hence $Y=2\Pi z+O(E)$, and the cut and uncut projections differ by $O(E)$ since retained eigenfunctions are bounded. Also $|Df\,R-Af|\le Ch_q$ by Taylor expansion in the affine region and compact support elsewhere. The Hessian contribution is bounded by $CF$.

Test \eqref{weak} against each retained eigenfunction by bounded $H^1$ approximation. The flux $D\nabla f$ contributes $-\mu_jD$ by the weak eigenfunction identity. The difference $Df\,D\nabla u-D\nabla f$ is supported on the transition shell and bounded there by $C\sqrt F$. Choose smooth compact $\zeta$ equal to one on the shell and zero near $q$. Then $\av{\zeta^2}\le CE$ and $\av{|\nabla\zeta|^2}\le C\av F$. Testing the eigenfunction equation by $\zeta^2\phi_j$ and using Young's inequality gives
\begin{equation}\label{weighted}
 \av{\zeta^2|\nabla\phi_j|^2}\le
 2\mu_j\norm{\phi_j}_\infty^2\av{\zeta^2}
 +4\norm{\phi_j}_\infty^2\av{|\nabla\zeta|^2}.
\end{equation}
The discrepancy is therefore bounded by $C\av F^{1/2}(E+\av F)^{1/2}$. The extra factor in \eqref{weighted} gives an error of order $E+\av F$ without assuming bounded eigenfunction gradients on a Lipschitz domain. In the constant block use \eqref{matrix}. The resulting coefficients are absolutely continuous, proving \eqref{mode}. In particular $\int_t^{t+1}|e|\le CE(t)$ at regular starting times. A regular time immediately to the left suffices for unit-interval estimates with an exponential envelope.

\subsection{The part outside the finite projection}
Put $H=E-|Y|^2/2$, of unspecified sign. We have for small $E$
\begin{equation}\label{high}
 \D\ge 2rH-Y^\top BY-CE^{1+\theta}.
\end{equation}
For $\D>C_0E$ take $C_0$ large using \eqref{mode}. Otherwise the integrated remainders in \eqref{taylor} are small as before. The retained part of the quadratic dissipation is exactly $-(2\Pi z)^\top B(2\Pi z)$ by \eqref{matrix}. The omitted nonconstant modes contribute at least $4r$ times their squared norm by the spectral form of Neumann energy. The omitted constant part has norm $O(E)$. Substitute $Y=2\Pi z+O(E)$ and $E\le2\norm z_2^2+CE^{1+\theta}$. The errors $E^{3/2}$ and $E^2$ fit \eqref{high}.

For $\rho<r'<r$ this gives on a sufficiently small tail
\begin{equation}\label{bootstrap}
 \mathrm dE+2r'E\dd t\le C|Y|^2\dd t .
\end{equation}
If $E=O(e^{-bt})$, the forcing in \eqref{mode} has the same order in unit-interval integral. Variation of constants with $\norm{e^{Bt}}\le C(1+t)^{p-1}e^{-\rho t}$ gives $Y=O(e^{-at})$ for all $a<\min(b,\rho)$ by summing the unit intervals. Equation \eqref{bootstrap} yields $E=O(e^{-2at})$. Starting with \eqref{sym}, take $a=3b/4$ while $b\le\rho$. Each step multiplies $b$ by $3/2$ since $2a=3b/2<2r'$. In finitely many steps $b>\rho$, so $\int^\infty e^{\rho t}|e(t)|\dd t<\infty$. The exact semigroup bound now gives $|Y|\le C(1+t)^{p-1}e^{-\rho t}$. Integrating \eqref{bootstrap} again and factoring differences of squares proves \eqref{envelope}.

\subsection{Leading term and sharpness}
Use the spectral projection $P_s$ of $B$, possibly nonorthogonal. For a regular late time $t_0$ set
\[
 c_s=e^{-B_s t_0}P_sY(t_0)+\int_{t_0}^\infty e^{-B_s t}P_s e(t)\dd t .
\]
The integral converges by \eqref{mode} and \eqref{envelope}. On the slow space the tail integral after multiplication by $e^{B_s t}$ is bounded by a polynomial times $e^{-2\rho t}$. On its invariant complement the semigroup has strictly faster exponential decay. Variation of constants thus gives $Y=e^{B_s t}c_s+O(e^{-(\rho+\eps_1)t})$ for some $\eps_1>0$.

Subtracting the equation for $|Y|^2/2$ using \eqref{high} cancels the matrix pairing:
\[
 \mathrm dH+2rH\dd t\le (CE^{1+\theta}+|Y||e|)\dd t .
\]
By \eqref{envelope} the right side on unit intervals decays strictly faster than $e^{-2\rho t}$. Integration gives $H\le Ce^{-(2\rho+\eps_2)t}$. A one-sided bound suffices. Indeed $v=q+Q^{1/2}\I Y$ is strictly positive for large times and
\begin{equation}\label{relative}
 \av{h_v(u)}=E-\av{h_q(v)}-\av{\log(v/q)\cdot(u-v)}
            =H+O(E^{3/2}) .
\end{equation}
The middle entropy is $|Y|^2/2+O(|Y|^3)$ by orthonormality. The linear part of the logarithm pairs $Y$ with the uncut projection minus $Y$, which costs $O(|Y|E)$. The remaining term costs $O(|Y|^2\norm{u-v}_1)=O(E^{3/2})$. Nonnegativity supplies the missing lower bound for $H$. The root inequality gives \eqref{profile}, and substitution gives \eqref{profE} with a possibly smaller positive $\eps$. These relations hold first at regular times. For exceptional times the $L^1$ estimate passes by continuity, and the upper relative entropy bound passes by lower semicontinuity since $v$ is continuous and uniformly positive. Using \eqref{relative} again gives the two-sided entropy expansion there too.

For sharpness take $u_0=q+\epsilon Q^{1/2}\I w$ for a real slow vector exciting a longest Jordan chain. These bounded positive data are compatible for small $\epsilon$ and admit solutions by Section~\ref{sol}. The initial entropy is $O(\epsilon^2)$, so the small-tail argument starts at zero. Each step from $E\le C\epsilon^2 e^{-bt}$ gives unit forcing $O(\epsilon^2 e^{-bt})$, $Y=O(\epsilon e^{-at})$, then $E=O(\epsilon^2e^{-2at})$ by \eqref{bootstrap}. With $b>\rho$ the coefficient formula at zero gives $c_s=\epsilon w+O(\epsilon^2)$. The longest-chain component persists. In real Jordan coordinates rotations preserve the norm of each conjugate pair, and reconstruction into $L^1$ is an injective finite-dimensional map. Thus the asserted order is attained for these data. The proof of Theorem~\ref{rate} is complete.

\paragraph{Sup-norm decay for bounded classical solutions.}
For uniformly bounded classical solutions on smooth domains the same envelope holds in the sup norm. The difference from $q$ solves a diagonal heat system with bounded matrix potential by the mean value formula. On a unit interval the heat semigroups map $L^a$ to $L^b$ with cost $Ct^{-n(1/a-1/b)/2}$ \cite{heat}. Gronwall gives bounded $L^a$ propagation. Duhamel on a fixed subinterval therefore gains $L^b$ whenever the exponent is below one. A finite subdivision with successive reciprocal exponents from one to zero yields the claimed bound from the preceding $L^1$ estimate.
\section{Activation and relaxation in an open catalytic cycle}\label{example}
Consider the directed cycle and reversible branch in Figure~\ref{cycle},
\[
 C\xrightarrow{k} A+C\xrightarrow{k}B+C\xrightarrow{k}C,\qquad
 C\ \underset{\gamma}{\overset{\gamma}{\rightleftharpoons}}\ 2C .
\]
This synthetic model describes tracked species coupled to maintained reservoirs. In normalized concentrations it gives
\begin{equation}\label{cycleeq}
\begin{aligned}
 a_t&=D_a\Delta a+kc(1-a),\\
 b_t&=D_b\Delta b+kc(a-b),\\
 c_t&=D_c\Delta c+\gamma c(1-c).
\end{aligned}
\end{equation}
At $(1,1,1)$ each cycle edge carries flux $k$ and the reversible branch carries flux $\gamma$ in each direction. The stoichiometric subspace is $S=\R^3$. All constants $(a,b,0)$ are equilibria and the only minimal siphon is $\{C\}$. Thus positive catalyst mean suffices. The equilibrium Jacobian and its dissipative part are
\[
 A=\begin{pmatrix}-k&0&0\\k&-k&0\\0&0&-\gamma\end{pmatrix},
 \qquad \spec G=\{k,3k,2\gamma\}.
\]
For $\gamma>k$ all nonconstant blocks are triangular with strictly faster diagonal exponents. Hence $\rho=k$, $p=2$ and $\lambda_*=k$, while the entropy envelope has exponent $2k$.

For homogeneous initial values $(1+\alpha,1+\beta,\epsilon)$, $\epsilon>0$, put
$w=1+\epsilon(e^{\gamma t}-1)$ and $\tau=\gamma^{-1}\log w$. Then $\tau'=c$ and direct integration yields
\begin{equation}\label{explicit}
 c=\epsilon e^{\gamma t}/w,\qquad
 a=1+\alpha e^{-k\tau},\qquad b=1+(\beta+\alpha k\tau)e^{-k\tau}.
\end{equation}
Since $\tau=t+\gamma^{-1}\log\epsilon+o(1)$, for $\alpha\ne0$ the sum of absolute errors is asymptotic to $|\alpha|k\epsilon^{-k/\gamma}t e^{-kt}$. The entropy is asymptotic to half its square. The catalyst half-time for $\epsilon<1/2$ is $\gamma^{-1}\log((1-\epsilon)/\epsilon)$. This delay precedes the slow linear response and has a different origin.

For contrast take unit rates $A+B\rightleftharpoons2A+2B$. Only the signed difference is conserved up to scaling. The equal-mean class is the entire nonnegative diagonal ray and contains both zero and $(1,1)$. Thus the class alone cannot bound the concentrations, even though the entropy estimate bounds the means along each trajectory. Equal homogeneous seeds give $x'=x^2(1-x^2)$, so for $0<x_0<1/2$ the time to $1/2$ is
\[
 x_0^{-1}-2+\operatorname{artanh}(1/2)-\operatorname{artanh}(x_0).
\]
This algebraic delay occurs with a bounded entropy budget and fixed equilibrium.

\subsection{A spatial guarantee independent of seed shape}
On a reflecting interval of length $L$ assume $0\le c_0\le1$, $\av{c_0}=\epsilon>0$ and nonnegative $a_0,b_0$ with both deviations from one bounded by $M_a$ in sup norm. Here we analyze the bounded parabolic solution directly. Scalar comparison gives $0\le c\le1$ and traps $a,b$ in the initial deviation box, successively. Bounded measurable data follow by the heat integral equations, or bounded approximation at positive times. Jensen gives $\frac{\mathrm d}{\mathrm dt}\av c\le\gamma\av c(1-\av c)$, so the homogeneous half-time is a lower bound on the time when the minimum reaches $1/2$.

Let $S_t$ be the Neumann heat semigroup with diffusivity $D_c$, $z=e^{\gamma t}S_t c_0$, and put
\[
 v=\frac{z}{1+\gamma\int_0^t\norm{z(s)}_\infty\dd s}.
\]
Then $v_t-D_c\Delta v=\gamma v(1-\norm v_\infty)\le\gamma v(1-v)$, hence $c\ge v$. With $\lambda=\pi^2D_c/L^2$ and $S(t)=\sum_{n\ge1}e^{-\lambda n^2 t}$, the normalized cosine expansion gives
$\epsilon(1-2S(t))_+\le S_t c_0\le\epsilon(1+2S(t))$.
Indeed, each nonconstant normalized mode $\phi_n(x)=\sqrt{2}\cos(n\pi x/L)$ contributes at most $2\epsilon e^{-\lambda n^2t}$ in absolute value, since $c_0\ge0$ and $\norm{\phi_n}_\infty=\sqrt{2}$. The series is integrable at zero by summing the integrals. Consequently
\begin{equation}\label{c1}
 \min_x c(t,x)\ge
 \frac{(1-2S(t))_+}{1+(\epsilon^{-1}-1)e^{-\gamma t}
 +2\gamma\displaystyle\sum_{n\ge1}
 \frac{e^{-\lambda n^2 t}-e^{-\gamma t}}{\gamma-\lambda n^2}} .
\end{equation}
Each quotient is $\int_0^t e^{-\gamma(t-s)-\lambda n^2s}\dd s$, equal to $te^{-\gamma t}$ at resonance. Replacing $\lambda$ by a lower bound weakens the estimate. For $\lambda(m+1)^2>\gamma$, tails after $m$ in $S$ and the denominator sum including $2\gamma$ are bounded respectively by
\begin{equation}\label{tails}
 \frac{e^{-\lambda(m+1)^2t}}{1-e^{-\lambda(2m+3)t}},\qquad
 \frac{2\gamma e^{-\gamma t}}{m(\lambda-\gamma/(m+1)^2)} .
\end{equation}
Use increasing square gaps and $\sum_{n>m}n^{-2}\le1/m$.

For fixed geometry and coefficients, at $t=\gamma^{-1}\log(1/\epsilon)+s$ with $s$ fixed, both sums vanish as $\epsilon\downarrow0$ by \eqref{tails}. The lower bound tends to $(1+e^{-\gamma s})^{-1}$. For the reverse bound let $L_t(x)=xe^{\gamma t}/(1+x(e^{\gamma t}-1))$. Then $L_t(S_t c_0)$ is a supersolution since its residual is $-D_c L_t''(S_t c_0)|\nabla S_t c_0|^2\ge0$. The heat upper bound gives the same limit. Thus activation approaches this logistic profile uniformly in space and over seed shapes. The minimum is nondecreasing by comparison with a constant logistic solution. Its half-time is $\gamma^{-1}\log(1/\epsilon)+o(1)$, with no uniformity asserted as $D_c\downarrow0$.

If \eqref{c1} exceeds $1/2$ at $T$, then $c(T+s)\ge l(s)=(1+e^{-\gamma s})^{-1}$. Its time integral from zero is at least $s-\log(2)/\gamma$. Comparison for $a-1$ gives $M_a\exp(-k\int_0^s l)$ as upper bound in absolute value. In the $b-1$ equation the forcing is bounded by $k|a-1|$. The exponent up to the forcing time and that of propagation from there to $s$ add to the same integral. Thus
\begin{equation}\label{c2}
\begin{aligned}
 \norm{1-c(T+s)}_\infty&\le e^{-\gamma s},\\
 \norm{a(T+s)-1}_\infty&\le M_a\,2^{k/\gamma}e^{-ks},\\
 \norm{b(T+s)-1}_\infty&\le M_a\,2^{k/\gamma}(1+ks)e^{-ks}.
\end{aligned}
\end{equation}

\subsection{A 109-minute bound and a numerical comparison}
Take the concentration unit $C_*=1$ mM and the following illustrative parameters:
\[
 \begin{gathered}
 L=3\ {\rm mm},\quad (D_a,D_b,D_c)=(1,0.8,0.5)\,10^{-9}\ {\rm m^2\,s^{-1}},\\
 (k,\gamma)=(0.002,0.005)\ {\rm s^{-1}},\qquad
 \epsilon=10^{-6},\quad M_a=0.5 .
 \end{gathered}
\]
The mean seed is 1 nM. For physical concentrations an order-$d$ arrow has coefficient equal to its normalized rate times $C_*^{1-d}$. Thus the two departures from $C$ have first-order coefficients $k,\gamma$, the departures from $A+C,B+C$ each have coefficient 2 and that from $2C$ has coefficient 5 in $\mathrm{L\,mol^{-1}\,s^{-1}}$. The diffusion scale is illustrative of aqueous orders of magnitude \cite[Table~1]{transport}. No chemical fit or material-specific prediction is intended.

With $\pi>3.14159$ take $\lambda_0=0.000548\ {\rm s^{-1}}$ and $m=8$. At $T=3450$ s the numerator in \eqref{c1} exceeds $0.696$ and the denominator is below $1.374$, giving a ratio above $1/2$ (outward evaluation gives $0.50756$ to five decimals). We can therefore apply \eqref{c2} from $T=3450$ s onward. Since $2^{k/\gamma}=4^{1/5}<1.32$ by $1.32^5>4$, after a further $s=3090$ s the bound for $b$ is below $0.00982$ and the catalyst error is below $2\cdot10^{-7}$. All three bounds decrease thereafter. Thus \emph{every allowed initial profile is within 10 micromolar of equilibrium in each component everywhere by $T+s=6540$ seconds, or 109 minutes}. The guarantee is independent of the placement of the seed.

\paragraph{Scope.}
The Lean theorem \leanname{minute_guarantee} bounds every bounded parabolic solution with the specified initial $L^2$ trace. It proves a pointwise estimate for all subsequent times. The finite-volume runs below illustrate how early particular profiles cross the tolerance.

\paragraph{Rigorous evaluation.}
To certify these bounds, enclose each $e^{-x}$ by evaluating the alternating series for $e^{-x/1024}$ through degrees 17 and 16 for the lower and upper bounds, respectively. Round positive endpoints outward to multiples of $10^{-28}$ before each of ten squarings. All reduced arguments lie in $[0,1]$. Reverse endpoints when dividing by a negative denominator and apply \eqref{tails}.

\begin{figure}[ht]
\centering\includegraphics[width=\linewidth]{figures/bounds.pdf}
\caption{Left, the computed catalyst mean and minimum against \eqref{c1}. Right, the observed maximum error for the cosine data on 256 cells and the common upper estimate \eqref{c2} from 57.5 minutes onward. The horizontal line is the 1\% threshold. The guarantee covers all allowed profiles.}\label{curves}
\end{figure}

\paragraph{Numerical comparison.}
For $w=\cos(\pi x/L)$ take $(a_0,b_0,c_0)=(1.4+0.1w,1-0.2w,\epsilon(1+0.9w))$. We used cell-centered second differences with a repeated endpoint ghost value, a sparse implicit BDF integrator and interpolated events. The relative tolerance was $2\cdot10^{-10}$, with absolute tolerance $10^{-4}$ times that number. Tight runs divide both by ten. Table~\ref{runs} reports mean catalyst half-time and downward crossing of maximum absolute error through $0.01$.
\begin{table}[!ht]
\centering\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Profile and cells & Half-time (min)& Crossing (min)& Error at 109 min\\\midrule
Cosine, 32 &46.09837&90.89294&0.00159428\\
Cosine, 64 &46.09830&90.89279&0.00159426\\
Cosine, 128 &46.09828&90.89275&0.00159425\\
Cosine, 256 &46.09827&90.89274&0.00159425\\
Cosine, 256 tight &46.09827&90.89274&0.00159425\\
Reflect $c_0$ only, 256 tight &46.09827&90.89649&0.00159528\\
Flat $c_0$ only, 256 tight &46.05170&90.79962&0.00158377\\
All flat, 256 tight &46.05170&90.79870&0.00158363\\\bottomrule
\end{tabular}
\caption{Matched initial means $(1.4,1,10^{-6})$. The last three rows change placement without changing any mean.}\label{runs}
\end{table}
\par
Successive spatial differences in crossing time shrink by a factor near four. Reflecting only the catalyst preserves its half-time by symmetry and changes the whole-system crossing by about $0.23$ s. No universal ordering follows. A separate homogeneous check starting at $(1.5,1,\epsilon)$ on 24 cells gave $93.07102$ min and maximum sampled discrepancy $1.34\cdot10^{-8}$ against \eqref{explicit}. Because its initial mean of $A$ differs, this check does not isolate the effect of placement.

Across all runs, concentrations remained positive at the sampled times without clipping, and every sampled entropy increment was negative. The largest absolute residual in the instantaneous discrete entropy identity was below $7\cdot10^{-18}\ {\rm s}^{-1}$. We paired the spatial operator with $\log u$ and added the edge differences $D_i\Delta u_i\Delta\log u_i$ divided by the squared mesh width and the reaction dissipation, averaging over cells. This residual tests discrete summation by parts. The 109-minute guarantee follows from the analytic comparison in \eqref{c1}--\eqref{c2}.
\section{Scope and further questions}
The uniform theorem identifies how much information about the initial distribution is needed when all profiles with the prescribed means and entropy budget are allowed. Homogeneous profiles make the seed condition necessary. For a more restricted family, spatial structure could give additional information about the time to equilibrium.

Two questions arise naturally. For unseeded data, can one predict the eventual active face from the initial state alone, before restarting the solution? For time-dependent tensors and drifts, what replaces the precise slow-mode expansion of Section~\ref{spectral}? The entropy estimate still gives a rate, but the fixed Neumann decomposition used here is no longer available in general. Interspecies cross-diffusion, degenerate diffusion and global classical existence also lie outside the present results.

\appendix
\small
\section{Dependence on the local boundary construction}\label{dep}
We use the numbering of \BB~\cite{bb}, version~1, except where we explicitly refer to this paper. Our $t_*,\ell_*,\mathcal G,N_d,T_d,K_c',\theta$ denote its $t,\ell,G,N,T,K,\chi$ in the local construction, and $\F$ denotes its reaction dissipation. Our $J$ is its joint discrepancy, distinct from the edge flux $J_e$.
\begin{description}
\item[Graph and selector.] Propositions 2.1--2.2 give the designated chains, donor trees, shifted inverse and path estimates on the positive resident box. Theorem 3.1 uses finite comparisons of terminal yields and complete high-vertex expansions. Definitions 4.1--4.3 supply the full cost, including the order of expectation in our equation~\eqref{outer}.
\item[Signed derivative.] Lemma 5.1 gives the scale derivatives. Lemma 6.1 and Proposition 6.2 supply exchange and donor transfer, (9)--(11). Proposition 7.1 supplies the one-point term (12). The primary comparison uses (13)--(14) and both parts of Section 9, with constants chosen in Section 9.3. The complement and shifted upper majorant are separate calculations in Section 10.
\item[Hessian and endpoints.] Equation (15) and the shifted-center argument give the slot estimate before tensor decomposition. Section 11 evaluates the diagonal using (3)--(4). We replace the class ceiling by our bound~\eqref{margin} and the independent diagonal bound. The large-entropy cutoff in our Section~\ref{sol} plays no role in defining the local cost.
\end{description}
\paragraph{Where the conservation hypothesis enters.}
Appendix~A of \BB\ lists the original Lean 4.30 file stems, such as \texttt{ScaledFace} for \texttt{scaledFaces}. All file and line references below use the Lean 4.35 layout of \href{https://palomar-registry.org/entry?id=PALOMAR-2026-12-15-000032\&version=1}{PALOMAR-2026-12-15-000032 v1}, commit \href{https://github.com/lixiviant-ai/palomar-spatial-global-attractor/tree/0eb5b80ace1032e29cf2719d1858a1eb16d84de4}{\texttt{0eb5b80ace10}}. In \texttt{Spatial/Part18.lean}, lines 878--891, \texttt{ScaledPlans} includes a ceiling for all compatible nonnegative points. The construction \texttt{scaledFaces} in Part21, line 1548 onward, discards that premise and uses a local resident box. Part17 invokes \texttt{plateauRadius} (Part16, lines 2217--2240) at line 913 and uses the resulting endpoint estimate at line 3449. The ceiling is needed only at a mean in the tube. Increasing the missing threshold at Part17, line 931 preserves a separate upper bound. Part17, lines 2385--2396 and 2692, need the diagonal bound at the internal half floor. This explains the replacement for the call at line 3625. The conservative solution also uses conservation for integrability. Our Proposition~\ref{energy} supplies it. The formal theorem in that archive retains its original hypotheses.

\section{Guide to the formal proofs}\label{formal}
The \href{https://github.com/lixiviant-ai/palomar-spatial-uniform-relaxation/tree/ea1a68548503c881d15778604a70408075cbcc3a}{Lean 4.35 library for this paper (\texttt{ea1a68548503})} uses Mathlib.\ifx\PalomarID\empty\else\ Palomar record \PalomarID.\fi{} The comparison file states the continuum results using normalized volume, the weak identity and strong $L^2$ approximation of Sobolev gradients by ambient $C^1$ functions. The table includes supporting results beyond the nine declarations in the comparison file. Names omit namespaces.

\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.39\linewidth}>{\raggedright\arraybackslash}p{.43\linewidth}l@{}}
\toprule
Result & Selected declarations or method & Status\\\midrule
1. Attraction and support & \leanname{seeded_attraction}, \leanname{active_attraction} & Lean\\
2. Uniform criterion & \leanname{prescribed_criterion} & Lean\\
3. Entropy and exclusion & \leanname{spatialEnergy}, \leanname{boundary_estimate}, \leanname{finiteWindow} & Lean\\
4. Static rate and slow modes & \leanname{static_quotient}, \leanname{expansion_family}, \leanname{sharp_attainment} & Lean\\
5. Classical solutions & \leanname{classical_green_sup} & Lean\\
6. Reflecting interval & \leanname{activation}, \leanname{relaxation}, \leanname{minute_guarantee} & Lean\\
7. Sampled profiles & Finite-volume comparison & Numerical\\
\bottomrule
\end{tabular}
\end{center}

The comparison uses linear invariants to specify the compatibility class. It expresses seeding by quantification over nonempty siphons, so the condition holds automatically if none exist. A continuous representative is unique on $[0,\infty)$, regardless of its extension to negative times. For classical solutions, the input is the scalar Neumann Green identity for each species, with continuous ambient extensions of the values and first derivatives. The proof derives positivity and the renormalized identity. The geometric passage from a normal derivative to Green's identity is conventional. The interval estimate assumes the solution with the stated trace. Neither general classical existence nor the numerical trajectories are formalized. Historical comparisons and the physical choice of parameters are outside the formal claims.

\paragraph{Reproducibility and assistance.}
The rational calculation, finite-volume scripts and numerical tables are separate from the Lean library. The contributor directed the work. GPT-6.3 Astra and Gemini Neon assisted with the arguments, literature searches, numerical reproduction, figures, manuscript and Lean proofs. The formalization has undergone automated checks and self-review. No independent human review is claimed. No experimental data were used.

\end{document}